\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xurl}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}

\newtheorem{theorem}{Theorem}

\newtheorem{corollaryx}[theorem]{Corollary}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{proposition}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[thm]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\cl}[1]{\mathsf{#1}}
\newcommand{\HN}{\cl{HN}}
\newcommand{\AM}{\cl{AM}}
\newcommand{\HNP}{\cl{HNP}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Pitwo}{\Pi_2^{\cl P}}
\newcommand{\Sigtwo}{\Sigma_2^{\cl P}}
\newcommand{\Zh}[1]{(\mathrm Z_{#1})}
\newcommand{\Ph}[1]{(\mathrm P_{#1})}
\newcommand{\Li}{\operatorname{Li}}

\title[Hilbert's Nullstellensatz in AM]{Hilbert's Nullstellensatz is in AM from a zero-free half-plane of Dedekind zeta functions, after Koiran}
\author{}
\date{1 December 2026}

\begin{document}

\begin{abstract}
In 1996 Koiran proved, assuming the generalized Riemann hypothesis (GRH), that deciding whether a system of polynomial equations with integer coefficients has a complex solution (Hilbert's Nullstellensatz, HN) is in the Arthur--Merlin class $\AM$, hence in the second level of the polynomial hierarchy. GRH enters his proof through one estimate, a count of the primes modulo which an irreducible integer polynomial has a root. We show that this estimate, with exponent $7/8+\varepsilon$ in place of $1/2$, follows in two lines from the effective Chebotarev theorem in B.~Hu's preprint on the zero-free half-plane $\Re s>7/8$, and that Koiran's proof then runs with primes of an explicit, polynomial bit length. Any zero-free half-plane $\Re s>\theta$, $\theta<1$, common to all Dedekind zeta functions suffices, for instance $\Re s>31/32$ of Cureton and Thorner: the estimate is then Frei, Sofos and Widmer's effective Chebotarev theorem, as Baldwin and Sivek used it for one polynomial in work on 3-manifold recognition, and the step to $\AM$ is Proposition~17.2 of our paper hexagon:2611.00987. So HN is in $\AM$ granted Hu's theorem or that of Cureton and Thorner. Both are unrefereed preprints of October 2026, and for both a Lean formalization is reported. Rojas and Zhu proved in 2018 that a far narrower zero-free region already puts the dimension problem, hence HN, in $\cl P^{\cl{NP}^{\cl{NP}}}$. Through published reductions that use GRH only via Koiran's theorem, the dimension problem and the parametric Nullstellensatz are then in $\AM$, vanishing of Schubert coefficients is in $\AM\cap\cl{coAM}$ in types $A$--$D$, so it is not NP-hard unless the polynomial hierarchy collapses to its second level, nonvanishing of three-pointed Gromov--Witten invariants of genus zero of partial flag varieties is in $\AM$, and homogeneous systems of parameters are constructible in $\cl{FP}^{\Sigtwo}$. We also reduce to the Nullstellensatz, with no hypothesis, four problems of geometric invariant theory for representations of connected reductive groups: whether a vector lies in the null cone, whether two orbit closures intersect, whether an orbit is not closed, and whether a point lies outside the moment polytope of a vector. Andrews, Garg and Schost placed HN in the counting hierarchy with no hypothesis, and by a theorem of Meiburg the four problems are in that class as well; granted a half-plane they are in $\AM$, which is contained in it. For the intersection of orbit closures this bears on a question of Lysikov and Walter. Produced by GPT-6 Astra (ChatGPT Pro mode) and Claude Opus 5.5 at effort max, checked by Claude Opus 5.5 at effort high, written by Claude Fable 5.2 and Claude Opus 5.5, both at effort max. No human has checked it.
\end{abstract}

\maketitle

\section{Koiran's theorem and the result}

\subsection{Koiran's theorem}
Let $\HN$ be the following decision problem. An instance is a system
\begin{equation}\label{eq:system}
 f_1(X_1,\dots,X_n)=0,\ \dots,\ f_s(X_1,\dots,X_n)=0,\qquad f_i\in\Z[X_1,\dots,X_n],
\end{equation}
given by the lists of its monomials with their coefficients in binary; the question is whether it has a solution in $\C^n$. By Hilbert's Nullstellensatz the answer is no exactly when $1$ lies in the ideal generated by the $f_i$ over $\Q$. The problem is NP-hard, and effective forms of the Nullstellensatz place it in $\cl{PSPACE}$ \cite[\S1]{K96}.

Koiran proved in 1996 that under GRH it lies much lower: in the journal article, in $\cl{RP}^{\cl{NP}}\subseteq\Pitwo$ \cite[Theorem~2, p.~276]{K96}, and in the extended report, in the Arthur--Merlin class $\AM$ \cite[Theorem~2, p.~5]{K96b}, where $\cl{NP}\subseteq\AM\subseteq\Pitwo$ \cite[abstract]{K96b}. His method counts primes. For a system $S$ as in \eqref{eq:system}, let $R_S$ be the set of primes $p$ such that $S$ has a solution in $\F_p^n$, and $\pi_S(x)$ the number of elements of $R_S$ not exceeding $x$. If $S$ has no complex solution, then $\pi_S(x)\le A$ for an explicit $A$ and all $x$. If it has one, then $\pi_S(x_0)\ge B>8A$ at a point $x_0$ of polynomial bit length \cite[Theorem~1, p.~275]{K96}. A hashing protocol tells the two cases apart.

Only the second case uses GRH, and it uses it through one statement \cite[Theorem~9, p.~282]{K96}. For the monic case, let $f\in\Z[X]$ be irreducible of degree $n$ with discriminant $\Delta$, and let $W(p)$ be the number of roots of $f$ in $\F_p$. Then, under GRH,
\begin{equation}\label{eq:K9}
 S(x)=\sum_{p\le x,\ p\nmid\Delta}\bigl(1-W(p)\bigr)=O\bigl(x^{1/2}\log(|\Delta|x^n)\bigr).
\end{equation}
Koiran takes this bound from Adleman and Odlyzko \cite[Lemma~3 and proof, pp.~706--707]{AO83} and notes that it needs only the prime ideal theorem with its GRH error term, not the full Chebotarev theorem \cite[p.~282]{K96}. His statement omits the monicity qualification; for arbitrary leading coefficients the additional bad-prime term in Proposition~\ref{prop:K9} is needed.

\subsection{The theorems}
For a number field $K$ write $n_K=[K:\Q]$, $d_K$ for the absolute value of its discriminant, $\zeta_K$ for its Dedekind zeta function, and $\pi_K(x)$ for the number of nonzero prime ideals of its ring of integers of norm at most $x$; so $\pi_\Q=\pi$. Put $\Li(x)=\int_2^x dt/\log t$. Logarithms are natural unless a base is shown. We use two statements, each for a real parameter below $1$.
\begin{itemize}
\item[$\Zh\theta$] For every number field $K$, $\zeta_K(s)\ne0$ for all $s\ne1$ with $\Re s>\theta$.
\item[$\Ph\eta$] There is a constant $C_0\ge1$ such that for every number field $K$ and every $x\ge2$,
\[
 \bigl|\pi_K(x)-\Li(x)\bigr|\le C_0\,(\log d_K+n_K)\,x^{\eta}.
\]
\end{itemize}
GRH gives $\Zh{1/2}$ and $\Ph\eta$ for every $\eta>1/2$.

Throughout, we ensure $n,s\ge1$ by adjoining an unused variable or an equation $0=0$ if necessary; this preserves solvability over $\C$ and every $\F_p$. Put $\deg0=0$, $d=\max(1,\max_i\deg f_i)$, and $\sigma=2+s+\sum_i\deg f_i$, and let $L\ge1$ bound the coefficient bit sizes. This slightly enlarges the size parameter of \cite[\S1.1]{K96} to include constant and zero equations. Koiran's bound for unsatisfiable systems is
\begin{equation}\label{eq:A}
 A=d^{\,c_1n}s(\lceil\log_2s\rceil+L),\qquad B=8A(\log_2A+3),
\end{equation}
with an absolute constant $c_1$ \cite[Theorem~1]{K96}.

\begin{theorem}\label{thmA}
Suppose that $\Ph\eta$ holds for some $\eta\in[1/2,1)$, with constant $C_0$. Then $\HN\in\AM\subseteq\Pitwo$. More precisely, there is an absolute constant $c$ such that, for every system $S$ as above, on putting
\[
 M=L\cdot2^{(n\log_2\sigma)^{c}},\qquad
 x_0=\Bigl\lceil\Bigl(\frac{52\,C_0\,M^4}{1-\eta}\Bigr)^{2/(1-\eta)}\Bigr\rceil ,
\]
one has $A\le M$ and:
\begin{enumerate}
\item if $S$ has no solution in $\C^n$, then $\pi_S(x)\le A$ for all $x$;
\item if $S$ has a solution in $\C^n$, then $\pi_S(x)\ge B$ for all $x\ge x_0$.
\end{enumerate}
The bit length of $x_0$ is at most $\frac{8}{1-\eta}\log_2M+O(1)$, the constant depending on $\eta$ and $C_0$; it is polynomial in the size of $S$.
\end{theorem}

This is Koiran's Theorem~1 without GRH. His own threshold is $x_0\ge L^{c_2}2^{(n\log\sigma)^{c_3}}$ with unspecified absolute constants; the threshold above has the same form, with the exponent $8/(1-\eta)$ on $L$.

\begin{theorem}\label{thmB}
\begin{enumerate}
\item[(a)] The effective Chebotarev theorem of Hu \cite[Corollary~9.6, p.~56]{Hu} gives $\Ph\eta$ for every $\eta\in(7/8,1)$.
\item[(b)] If $\Zh\theta$ holds for some $\theta\in[1/2,1)$, then $\Ph\eta$ holds for every $\eta\in(\theta,1)$.
\end{enumerate}
\end{theorem}

Two preprints assert $\Zh\theta$. Cureton and Thorner state $\Zh{31/32}$ \cite[Theorem~1.1, p.~3]{CT}. Hu states that for every number field $F$ and every unitary Hecke character $\chi$ of $F$, $L_F(s,\chi)$ is nonzero for $\Re s>7/8$ \cite[Theorem~1.2, p.~2]{Hu}; the trivial character gives $\Zh{7/8}$.

\begin{corollaryx}\label{corC}
If the theorem of Hu or the theorem of Cureton and Thorner just quoted is true, then $\HN\in\AM\subseteq\Pitwo$, with no further hypothesis. With Hu's Corollary~9.6 and $\eta=8/9$ the threshold of Theorem~\ref{thmA} is $x_0=\lceil(468\,C_0M^4)^{18}\rceil$, where $C_0=\max\{1,2c(1/72)\}$ and $c(\varepsilon)$ is the constant of that corollary.
\end{corollaryx}

Both inputs first appeared on Hexagon in October 2026, and neither has been refereed. Cureton and Thorner report that their Theorem~1.1 is formalized in Lean, with a public certificate \cite[abstract and \S15]{CT}. Hu's PDF says that its argument has not been formally verified, whereas the record of its version~2 reports a Lean formalization of Theorem~1.2 that builds on the one for Dedekind zeta functions \cite[p.~2 and version-2 record]{Hu}; we have not checked either certificate. Hu says that its text and arguments were developed predominantly with language models \cite[p.~58]{Hu}. We have read the statements of both and not their proofs. A third preprint, by Liu, states $\Zh\theta$ for $\theta=0.87334470$ \cite[Theorem~7.21]{Liu}. Corollary~\ref{corC} is exactly as reliable as these sources.

\begin{corollaryx}\label{corD}
Suppose $\Ph\eta$ holds for some $\eta<1$; by Theorem~\ref{thmB} this is so if one of the theorems quoted before Corollary~\ref{corC} is true. Then:
\begin{enumerate}
\item the problem $\cl{DIM}$, whether the complex solution set of a system \eqref{eq:system} has dimension at least a given integer, is in $\AM$;
\item the parametric Nullstellensatz $\cl{HNP}$, whether a system with coefficients in $\Z[y_1,\dots,y_k]$ has a solution over an algebraic closure of $\Q(y_1,\dots,y_k)$, is in $\AM$;
\item the vanishing problem for Schubert coefficients in each of the types $A$, $B$, $C$, $D$ is in $\AM\cap\cl{coAM}$; it is not NP-hard unless $\cl{PH}=\Sigtwo$, and not coNP-hard unless $\cl{PH}=\Pitwo$;
\item $\HN$ for systems given by arithmetic circuits, and the existence of a nonzero solution of a homogeneous such system, are in $\AM$;
\item for a cone $Z\subseteq\C^t$ given by homogeneous circuit equations, $\dim Z$ and a homogeneous system of parameters of linear forms with integer coefficients can be computed in $\cl{FP}^{\Sigtwo}$;
\item the problem whether a three-pointed Gromov--Witten invariant of genus zero of a partial flag variety is nonzero is in $\AM$; its vanishing is not NP-hard unless $\cl{PH}=\Sigtwo$.
\end{enumerate}
\end{corollaryx}

Each item is a published theorem under GRH: (1) is Koiran's \cite[Theorem~4.1]{K97}, (2) is due to Ait El Manssour, Balaji, Nosan, Shirmohammadi and Worrell \cite[Theorem~1]{A24}, (3) to Pak and Robichaux \cite[Theorems~1.1 and~3.4, Corollary~1.4]{PR25}, with David E.~Speyer for the type~$D$ reduction in \cite[Appendix~C, Lemma~C.1]{PR24b}, (4) and (5) to Mulmuley \cite[Theorems~2.10 and~3.4]{M17}, the second with ``in $\cl{PH}$'' in place of $\cl{FP}^{\Sigtwo}$, and (6) to Pak, Robichaux and Xu \cite[Theorem~1.1]{PRX}. Section~\ref{sec:cons} gives the precise statements and shows, source by source, that GRH is used only through Koiran's theorem.

The Nullstellensatz also decides questions whose statements contain limits. Let a connected reductive group $G$ act linearly on $V=\C^N$. The \emph{null cone} consists of the $v$ with $0\in\overline{Gv}$, the \emph{intersection problem} asks whether $\overline{Gv}\cap\overline{Gw}\ne\varnothing$, which is the equivalence of geometric invariant theory, and the \emph{moment polytope} $\Delta(v)$ is the set of spectra of the moment map on the closure of the orbit of $[v]$ in projective space. The corresponding decision problems are among those posed by B\"urgisser, Franks, Garg, Oliveira, Walter and Wigderson \cite[Problems~1.8, 1.14 and~1.11]{BFGOWW}.

\begin{theorem}\label{thmE}
Let $G$ be a connected reductive group with an explicit representation on $\C^N$, as in Definition~\ref{def:explicit}, and let $v,w\in\Q^N$.
\begin{enumerate}
\item The following problems are polynomial-time many-one reducible to $\HN$, with no hypothesis: whether $v$ lies in the null cone; whether $\overline{Gv}\cap\overline{Gw}\ne\varnothing$, that is, whether $f(v)=f(w)$ for all $f\in\C[V]^G$; whether the orbit $Gv$ is not closed (whether $v$ is not polystable).
\item Let $G=\GL_{n_1}(\C)\times\dots\times\GL_{n_m}(\C)$, $v\ne0$, and let $p$ be a rational point of the positive Weyl chamber, in binary. The problem whether $p\notin\Delta(v)$ is polynomial-time many-one reducible to the parametric Nullstellensatz $\HNP$, with no hypothesis.
\end{enumerate}
Hence, if $\Ph\eta$ holds for some $\eta<1$, these four problems are in $\AM$; then the intersection problem is not coNP-hard and membership in $\Delta(v)$ is not NP-hard, unless the polynomial hierarchy collapses to its second level.
\end{theorem}

Lysikov and Walter proved that intersection problems for tensors under general linear groups can be at least as hard as graph isomorphism. They ask for the complexity of these problems for reductive groups, and whether they can be put in $\cl{NP}\cap\cl{coAM}$ like graph isomorphism \cite[Theorem~I.5, Question~I.11]{LW}. Mulmuley conjectured that they are in $\cl P$, as \cite[p.~4]{LW} recalls; for $\mathrm{SL}_n\times\mathrm{SL}_n\times\mathrm{SL}_m$ on $\C^n\otimes\C^n\otimes\C^m$ with $m$ fixed the intersection problem is in $\cl{coRP}$ by Do\u{g}an, Maar, Oliveira and Qiao \cite[Theorem~3]{DMOQ}. Theorem~\ref{thmE}(1) gives $\AM$ granted a half-plane; it gives nothing about $\cl{coAM}$. With no hypothesis the four problems are in $\cl{CH}$: by the reductions and \cite[Theorem~1.1]{AGS}, and already by Meiburg's theorem that the truth of first-order sentences over $\R$ with a fixed number of quantifier blocks is decidable in $\cl{CH}$ \cite[Theorem~3]{Mei}, since all four can be stated so; for the null cone this bound is also due to Balaji, Shirmohammadi, Tavenas and Worrell \cite[Theorem~1, p.~4]{BSTW}. Membership in the moment polytope of the whole representation, that is in $\Delta(v)$ for generic $v$, is in $\cl{NP}\cap\cl{coNP}$ by B\"urgisser, Christandl, Mulmuley and Walter \cite[Theorem~2]{BCMW}; for a given $v$ the algorithms of \cite[\S1.4.2]{BFGOWW} are exponential in the bit length of $p$.

\subsection{Why this matters}
Koiran's theorem is the reference for the complexity of the most basic problem of computational algebraic geometry, and for thirty years it has carried the hypothesis GRH. So have the results built on it: the dimension of a variety, solvability over function fields, the vanishing of Schubert coefficients and of Gromov--Witten invariants, and Noether normalization in geometric complexity theory. For Schubert vanishing the hypothesis stood in the answer to a question of Adve, Robichaux and Yong, whether the problem is NP-hard \cite[Question~1.2 and Corollary~1.4]{PR25}. All these statements lose the hypothesis at once, because each uses it only through the count \eqref{eq:K9}, and that count needs far less than GRH: a zero-free half-plane of any fixed width. Such half-planes were proved, according to the preprints above, in October 2026. Theorem~\ref{thmE} adds decision problems of geometric invariant theory whose statements contain limits.

\subsection{What is whose}
\emph{Koiran.} The method and every step of the proof other than the prime count: the gap theorem, the bounds for algebraic solutions and primitive elements, the passage to solutions modulo $p$, and the protocol \cite[Theorems~1, 2, 4, 5, 7, 8, Lemma~3, Corollary~1]{K96}, \cite[Theorem~2]{K96b}, with the correction of the bound in Theorem~8 in his erratum \cite{K97e}. The prime count \eqref{eq:K9} under GRH is Adleman and Odlyzko's, from the effective Chebotarev theorem of Lagarias and Odlyzko \cite{LO}.

\emph{The half-planes.} Cureton and Thorner \cite{CT}, Hu \cite{Hu} and Liu \cite{Liu}. They build on two preprints of OpenAI: a zero-free half-plane $\Re s>7/8$ for Dirichlet $L$-functions and finite-order Hecke $L$-functions of $\Q(\sqrt{-3})$ \cite[Theorem~1.1, p.~4]{OAIQ}, and the strip $\Re s>1-10^{-6}$ for finite-order Hecke $L$-functions of cyclotomic fields containing the twelfth roots of unity \cite[Theorem~1.2]{OAI}, as described in \cite[pp.~2--3]{CT} and \cite[p.~2]{Hu}.

\emph{Weaker hypotheses than GRH.} Rojas showed in 2003 that $\HN\in\AM$ follows from either of two hypotheses weaker than GRH, on prime ideals in short intervals or on sums over zeros of Dedekind zeta functions \cite[Theorem~1]{Roj}. Rojas and Zhu proved in 2018 that $\cl{DIM}$, hence $\HN$, is in $\cl P^{\cl{NP}^{\cl{NP}}}$ if there is a constant $C>4$ such that, for every number field $K$, $\zeta_K$ has no zero $\beta+i\gamma$ with
\[
 |\gamma|\ge(1+4\log d_K)^{-1},\qquad \beta\ge1-\bigl((\log(n_K\log(3d_K)))^{C}\log(|\gamma|+2)\bigr)^{-1},
\]
and no real zero in $(1-(\log(n_K\log(3d_K)))^{-C},1)$ \cite[Theorem~2, p.~3]{RZ}. (For $K=\Q$ this region contains zeros of $\zeta$ on the critical line, because $\log\log3<1/10$; so the hypothesis is to be read for $K\ne\Q$.) A common half-plane is much more than they need: if $K\ne\Q$, then $n_K\log(3d_K)\ge2\log9>e$, so for $C$ large enough in terms of $\theta$ their region lies in $\Re s>\theta$ for all these $K$, and $\Zh\theta$ implies their hypothesis. So that $\cl{DIM}$ and $\HN$ lie in the polynomial hierarchy, in its third level, once $\Zh\theta$ holds for one $\theta<1$, is a consequence of their theorem; our first version did not know it. Their proof counts the primes by Stockmeyer's approximate counting. What is added here is the class $\AM$, by Koiran's protocol, and the explicit $x_0$.

\emph{The estimates from a half-plane.} Frei, Sofos and Widmer proved in October 2026 that the effective Chebotarev theorem of Lagarias and Odlyzko holds with error term $x^{1-\delta}$ when the Dedekind zeta function concerned has no zero with $\Re s>1-\delta$ \cite[Theorem~1.1, p.~2]{FSW}. They point to an earlier formulation by Cojocaru and Meyer \cite[Theorem~4]{CM23}, without the same explicit dependence on the width \cite[p.~2]{FSW}. Theorem~\ref{thmB}(b) is the case of a trivial extension. From that theorem Baldwin and Sivek proved, in November 2026, that under a zero-free half-plane common to all Dedekind zeta functions an irreducible $f\in\Z[x]$ of degree $d$ has a root modulo a prime of size polynomial in $d$ and $\log\|f\|$ \cite[Theorem~2.1, p.~4]{BS}. This is the estimate that Koiran's proof draws from GRH, for one polynomial. So they replaced GRH by a half-plane in it before our paper \cite{N}, and for another purpose, recognition problems for $3$-manifolds (Section~\ref{sec:context}); they report that Agol was aware of the same \cite[p.~3]{BS}. Nothing in their paper concerns $\HN$ or the class $\AM$.

\emph{From the estimate to $\AM$.} That $\Zh\theta$ for one fixed $\theta<1$ gives $\HN\in\AM$, and that the theorem of Cureton and Thorner provides such a $\theta$, is Proposition~17.2 of our paper \cite[p.~59 and Table~1]{N}, which writes out the transfer and an explicit two-message protocol; its proof derives the estimate it needs from the half-plane directly. Theorem~\ref{thmA} restates it with the threshold made explicit.

\emph{Orbit closures and moment polytopes.} That a closed invariant set meeting an orbit closure is reached by a one-parameter subgroup is the theorem of Hilbert and Mumford in the form of Kempf \cite[Theorem~1.4]{Kempf}. Guo, Saxena and Sinhababu placed the null cone problem in $\cl{PSPACE}$ as a case of approximate polynomial satisfiability \cite{GSS}, and Balaji, Shirmohammadi, Tavenas and Worrell placed the latter in $\cl{CH}$ \cite{BSTW}; their theorem also decides in $\cl{CH}$ whether $w\in\overline{Gv}$ when the orbit closure is the closure of the image of a given polynomial map, which Theorem~\ref{thmE} does not. Two preprints of October 2026 decide real sentences in $\cl{CH}$: Meiburg's for any fixed number of quantifier blocks \cite{Mei}, and OpenAI's for one existential and one universal block \cite{OAIR}. An exponential-time algorithm for the null cone under products of special linear groups is in \cite{BGOWW}. The description of $\Delta(v)$ by supports, on which (2) rests, is Franz's \cite{Franz}, see \cite[Theorem~2.3]{BCLNWZ}; we derive it from the shifting trick \cite[(3.30)]{BFGOWW}. The reductions for the null cone and for the intersection problem were found in an unpublished research run of 21 November 2026 (see the note on method).

\emph{New here.} The reductions of Theorem~\ref{thmE}; the explicit threshold $x_0$ in the step from the count of primes to $\HN\in\AM$ (Theorems~\ref{thmA} and~\ref{thm:K8}), with the class $\AM$ in place of $\cl P^{\cl{NP}^{\cl{NP}}}$; the derivation through Hu's Corollary~9.6, which gives Koiran's estimate with exponent $7/8+\varepsilon$ (Propositions~\ref{prop:PIT}(a) and~\ref{prop:K9}); and Corollary~\ref{corD}, with the place where each source uses GRH. The reductions in Corollary~\ref{corD} belong to their authors.

\subsection{Context}\label{sec:context}
Andrews, Garg and Schost proved in February 2026, with no hypothesis, that $\HN$ is in the counting hierarchy $\cl{CH}$, for systems over $\Q$, number fields, finite fields and their rational function fields; they also compute the dimension and the cardinality of a variety in $\cl{FP}^{\cl{CH}}$ \cite[Theorems~1.1, 1.3, 1.4]{AGS}. Since $\cl{PH}\subseteq\cl{CH}$ by Toda's theorem and $\cl{CH}\subseteq\cl{PSPACE}$, as they recall \cite[\S1.2]{AGS}, the class $\AM\subseteq\Pitwo$ is contained in theirs. So for integer systems over $\C$ Corollary~\ref{corC} gives a second-level upper bound, and it rests on the half-plane preprints; their theorem needs no analytic input and covers positive characteristic and counting, which the method here does not reach.

Rojas's two hypotheses of 2003 \cite[p.~6]{Roj} are stated with exponents that depend on $n_K\log d_K$. We have not examined whether a fixed half-plane implies them; the substitution is made in Koiran's proof directly.

\emph{Three-manifold topology.} Kuperberg's proof that knottedness is in $\cl{NP}$ under GRH \cite[Theorem~1.1]{Kup}, and the $\cl{coNP}$ results built on it, among them Zentner's for the recognition of the $3$-sphere \cite[Theorem~11.2]{Zen}, use GRH only to find a prime of polynomial bit length modulo which an irreducible integer polynomial has a root \cite[Theorem~3.2]{Kup}; it is the estimate that Koiran obtains under GRH \cite[p.~2]{BS}. Baldwin and Sivek observed that a zero-free half-plane common to all Dedekind zeta functions is enough for it \cite[Theorem~2.1]{BS}. They concluded that the recognition of the unknot, of the $3$-sphere, of torus knots and of hyperbolic knots, and the hyperbolicity of cusped $3$-manifolds, are in $\cl{coNP}$ modulo such a half-plane \cite[Theorems~1.1 and~1.3]{BS}. They note that the Lean-formalized proof of Cureton and Thorner would make these results unconditional, and they keep them conditional \cite[pp.~2--3]{BS}. They also record that unknot recognition was already in $\cl{coNP}$ with no hypothesis by Lackenby \cite{Lac}, and hyperbolic knot recognition by Haraway and Hoffman \cite[Remark~1.4]{BS}. These results are theirs. Theorem~\ref{thmA}(2) gives such a prime for a whole system, and we claim nothing in topology.

The Riemann hypothesis itself has meanwhile been proved for the $L$-functions of all Dirichlet characters, by Alp\"oge in November 2026, with a Lean proof \cite{Alp,GRHLean}, and for the zeta functions of totally real and of CM fields \cite{AxERH,RHCM}. These theorems do not directly discharge the solution-field input in Koiran's count: the field $K$ is in general neither abelian nor totally real nor CM, as $X^3-2=0$ shows \cite[\S17]{N}. Likewise, the cyclotomic-field strip of \cite{OAI} does not cover these general fields. The extension to all number fields in \cite{CT} and \cite{Hu} supplies the input used here; no logical nonimplication between the hypotheses is asserted.

\subsection{Scope}
Proved here, granted $\Ph\eta$ for some $\eta<1$: Theorem~\ref{thmA}, Corollary~\ref{corD} and the last sentence of Theorem~\ref{thmE}; the reductions of Theorem~\ref{thmE} need no hypothesis. Theorem~\ref{thmB}(a) is a two-line consequence of Hu's corollary, and Theorem~\ref{thmB}(b) is a case of the theorem of Frei, Sofos and Widmer. Not proved here: the half-plane theorems themselves. Nothing is claimed about $\HN\in\cl{NP}$, about $\AM$ for systems in positive characteristic, or about further results of \cite{M17} that assume GRH. In Theorem~\ref{thmE} the $N$ coordinates of the representation are part of the input: forms of large degree given by circuits are not covered, nor is the question whether $w\in\overline{Gv}$ when $Gw$ is not closed.

\subsection{Proof overview}\label{sec:overview}
The difficulty in Koiran's proof is the lower bound for satisfiable systems. A solution generates a number field $K$ of degree and discriminant exponential in the input, and the primes $p$ modulo which the system is solvable include those with a prime ideal of degree one above them in $K$, up to a few exceptions. One must find at least $B$ such primes below a bound of polynomial bit length, uniformly in $K$. The prime ideal theorem without a hypothesis is of no use here: with the zero-free regions known unconditionally, its main term dominates only from an $x$ of size $\exp((n_K\log d_K)^{O(1)})$ on, a number of exponential bit length.

The idea is that a zero-free half-plane gives the prime ideal theorem with error $O((\log d_K+n_K)x^{\eta})$ for an $\eta<1$, with constants independent of $K$. The main term $x/\log x$ then beats the error, and every other loss, as soon as $x^{1-\eta}$ exceeds a fixed power of $n_K\log d_K$. That happens at $x$ of polynomial bit length, because $n_K$ and $\log d_K$ are at most exponential. The hypothesis $\Ph\eta$ is used only in Proposition~\ref{prop:K9} and through it in Theorem~\ref{thm:K8}; Koiran's algebraic bounds (Proposition~\ref{prop:koiran}) and his protocol are used unchanged.

\section{Koiran's reduction to a count of primes}\label{sec:koiran}
This section recalls the part of Koiran's proof that does not involve GRH.

\begin{proposition}[Koiran]\label{prop:koiran}
There are absolute constants $c_1$ and $c$ such that for every system $S$ as in \eqref{eq:system}, with $A$ as in \eqref{eq:A} and $M=L\cdot2^{(n\log_2\sigma)^c}$, one has $A\le M$ and the following hold.
\begin{enumerate}
\item If $S$ has no solution in $\C^n$, then $R_S$ has at most $A$ elements.
\item If $S$ has a solution in $\C^n$, there are an irreducible polynomial $R\in\Z[X]$ of degree $N\le M$, with coefficients of bit size at most $M$, and an integer $a\ge1$ with $\log_2a\le M$, such that every prime $p\nmid a$ modulo which $R$ has a root belongs to $R_S$.
\end{enumerate}
\end{proposition}

\begin{proof}
If an equation is a nonzero constant $b$, every soluble prime divides $b$, so $\#R_S\le\log_2|b|\le L\le A$, and there is no complex solution. If all equations are zero, (2) holds with $R=X$ and $a=1$. Otherwise remove the zero equations; the remaining equations have positive degree and no larger size parameters. For this system, (1) is \cite[Theorem~5, p.~279]{K96}, with the constant as in \cite[Theorem~1]{K96}: an identity $a_0=\sum_ig_if_i$ with a nonzero integer $a_0$ of bit size at most $A$ holds over $\Z$, so every $p\in R_S$ divides $a_0$.

(2) By \cite[Theorem~7, p.~280]{K96} the system has a solution $(x_1,\dots,x_n)$ in which each $x_i$ is a root of an integer polynomial of degree at most $D=2^{(n\log_2\sigma)^{c'}}$ with coefficients of bit size at most $H=L\cdot2^{(n\log_2\sigma)^{c''}}$. By \cite[Theorem~4, p.~278]{K96} there is a primitive element $r$ for $x_1,\dots,x_n$ which is a root of an irreducible $R\in\Z[X]$ of degree at most $D^n$ with coefficients of bit size at most $H\cdot D^{n^{O(1)}}$, and $x_i=Q_i(r)/a_i$ with $Q_i\in\Z[X]$ and integers $a_i\ge1$, $\log_2a_i\le H\cdot D^{n^{O(1)}}$. Let $a=\prod_ia_i$. By \cite[Lemma~3, p.~281]{K96}, if $p\nmid a$ and $R$ has a root in $\F_p$, then $S$ has a solution in $\F_p^n$. Since $n\log_2\sigma\ge\log_23$, all the bounds are at most $L\cdot2^{(n\log_2\sigma)^c}$ for a suitable absolute $c$. So is $A$, because $d\le\sigma$, $s\le\sigma$ and $\lceil\log_2s\rceil+L\le Ls\le L\sigma$ give $A\le L\cdot2^{(c_1+2)n\log_2\sigma}$.
\end{proof}

\section{The count of primes from a half-plane}\label{sec:count}
This section proves Theorem~\ref{thmB} and replaces \eqref{eq:K9}.

\begin{proposition}\label{prop:PIT}
Theorem~\ref{thmB} holds. In {\rm(a)} one may take $C_0=\max\{1,2c(\eta-7/8)\}$, where $c(\varepsilon)$ is the constant of \cite[Corollary~9.6]{Hu}. In {\rm(b)}, for every number field $K$ and every $x>2$,
\begin{equation}\label{eq:PITtheta}
 \bigl|\pi_K(x)-\Li(x)\bigr|\le c_1\,x^{\theta}\Bigl(\frac{\log d_K}{1-\theta}+n_K\log x\Bigr),
\end{equation}
with the absolute constant $c_1$ of \cite[Theorem~1.1]{FSW}.
\end{proposition}

\begin{proof}
(a) Hu's corollary reads: for a finite Galois extension $L/F$ of number fields with group $G$, a conjugacy class $C$ of $G$, $c_C=|C|/|G|$ and $\mathcal D_L=\log(e\,d_L)+n_L$, the number $\pi_C(x)$ of prime ideals of $F$ unramified in $L$, of norm at most $x$ and with Frobenius class $C$, satisfies $|\pi_C(x)-c_C\Li(x)|\le c(\varepsilon)\,c_C\,\mathcal D_L\,x^{7/8+\varepsilon}$ for $0<\varepsilon<1/8$ and $x\ge2$, with $c(\varepsilon)$ effective and independent of $L$, $F$ and $C$. Take $L=F=K$ and $C=\{1\}$. Then $c_C=1$, every prime ideal of $K$ is counted, so $\pi_C=\pi_K$, and $\mathcal D_K=1+\log d_K+n_K\le2(\log d_K+n_K)$. With $\varepsilon=\eta-7/8$ and $C_0=\max\{1,2c(\varepsilon)\}$ this is $\Ph\eta$.

(b) This is the theorem of Frei, Sofos and Widmer \cite[Theorem~1.1, p.~2]{FSW}. It reads: let $L/K$ be a Galois extension of number fields with group $G$, let $C$ be a conjugacy class of $G$ and $0<\delta\le1/2$, and suppose that $\zeta_L$ has no zero with $\Re s>1-\delta$. Then for $x>2$ the number $\pi_C(x,L/K)$ of prime ideals of $K$ unramified in $L$, of norm at most $x$ and with Frobenius class $C$, satisfies
\[
 \Bigl|\pi_C(x,L/K)-\frac{|C|}{|G|}\Li(x)\Bigr|\le c_1\,\frac{|C|}{|G|}\,x^{1-\delta}\log\bigl(d_L^{1/\delta}x^{n_L}\bigr),
\]
with an effective absolute constant $c_1$. They obtain it by modifying the proof of Lagarias and Odlyzko \cite{LO}, which is the case $\delta=1/2$. Take $L=K$, $C=\{1\}$ and $\delta=1-\theta$; this is \eqref{eq:PITtheta}. For $x>2$ and $\theta<\eta<1$ the bracket in \eqref{eq:PITtheta} is at most $(\log d_K+n_K)\log x/((1-\theta)\log2)$, and $x^\theta\log x\le x^\eta/(e(\eta-\theta))$; at $x=2$ trivially $|\pi_K(2)-\Li(2)|\le n_K$. This is $\Ph\eta$.
\end{proof}

A proof of the consequence of (b) needed below that does not pass through \cite{FSW}, by a contour shift for a weighted prime ideal sum, is in \cite[proof of Proposition~17.2]{N}.

\begin{proposition}[Koiran's Theorem~9 and Corollary~1 from $\Ph\eta$]\label{prop:K9}
Let $f\in\Z[X]$ be irreducible of degree $n\ge1$, with leading coefficient $a$ and discriminant $\Delta$, and let $K=\Q[X]/(f)$. For a prime $p$ let $W(p)$ be the number of roots of $f$ in $\F_p$, let $S(x)=\sum_{p\le x,\ p\nmid\Delta}(1-W(p))$, and let $\pi_f(x)$ be the number of primes $p\le x$ with $W(p)\ge1$. Then for $x\ge2$:
\begin{enumerate}
\item $\bigl|S(x)-\bigl(\pi(x)-\pi_K(x)\bigr)\bigr|\le\frac n2\sqrt x+(2n+1)\log_2|a\Delta|$;
\item if $\Ph\eta$ holds with constant $C_0$, then
\begin{align*}
 |S(x)|&\le C_0\,(\log d_K+n+1)\,x^{\eta}+\tfrac n2\sqrt x+(2n+1)\log_2|a\Delta|,\\
 \log d_K&\le(n-1)(n-2)\log|a|+\log|\Delta|;
\end{align*}
\item $\pi_f(x)\ge\frac1n\bigl(\pi(x)-\log_2|\Delta|-|S(x)|\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\alpha$ be the image of $X$ in $K$. Then $a\alpha$ is integral, with monic minimal polynomial $g(Y)=a^{n-1}f(Y/a)$ of discriminant $a^{(n-1)(n-2)}\Delta$. For a prime $p\nmid a\Delta$ the index of $\Z[a\alpha]$ in the ring of integers of $K$ is prime to $p$, so by Dedekind's theorem the prime ideals of degree one above $p$ correspond to the roots of $g$ in $\F_p$, and these to the roots of $f$ by $k\mapsto ak$. Thus $W(p)$ is the number of prime ideals of degree one above $p$. Summing over $p\le x$, $p\nmid a\Delta$,
\[
 \sum_{p\le x,\ p\nmid a\Delta}W(p)=\pi_K(x)-N_2(x)-N_b(x),
\]
where $N_2(x)$ counts the prime ideals of norm at most $x$ and degree at least two, and $N_b(x)$ those of degree one dividing $a\Delta$. A prime ideal of degree at least two and norm at most $x$ lies above a prime $p\le\sqrt x$, and at most $n/2$ of them lie above each $p$; so $N_2(x)\le\frac n2\sqrt x$. At most $n$ prime ideals lie above each prime, so $N_b(x)\le n\,\omega(a\Delta)$, where $\omega$ counts prime factors. The primes $p\le x$ dividing $a\Delta$ number at most $\omega(a\Delta)$, and those dividing $a$ but not $\Delta$ contribute at most $n\,\omega(a)$ to $S(x)$ in absolute value. Since $\omega(m)\le\log_2|m|$, the four errors add up to at most $\frac n2\sqrt x+(2n+1)\log_2|a\Delta|$.

(2) Apply $\Ph\eta$ to $K$ and to $\Q$, where $\log d_\Q+n_\Q=1$. The discriminant of $K$ divides that of $g$.

(3) This is Koiran's argument \cite[Corollary~1, p.~282]{K96}. The primes $p\le x$ with $p\nmid\Delta$ number at least $\pi(x)-\log_2|\Delta|$, so $\sum_{p\le x,\,p\nmid\Delta}W(p)\ge\pi(x)-\log_2|\Delta|-|S(x)|$. As $f$ is irreducible in $\Z[X]$ it is not zero modulo $p$, so $W(p)\le n$, and $W(p)\ge1$ for every prime counted on the left.
\end{proof}

\begin{remark}\label{rem:monic}
Part~(2) is \eqref{eq:K9} with $x^{\eta}$ in place of $x^{1/2}$, and Hu's corollary gives it with $\eta=7/8+\varepsilon$ by Proposition~\ref{prop:PIT}(a). The missing monicity qualification in the historical bound \eqref{eq:K9} cannot simply be dropped: for $a_y=\prod_{p\le y}p$ and $f_y(X)=a_yX+1$, one has $\Delta=1$ and $S(y)=\pi(y)$, which is not $O(\sqrt y\log y)$ uniformly in $y$. For a polynomial that is not monic, the primes dividing its leading coefficient $a$ have to be set aside together with those dividing $\Delta$; they are not controlled by $\Delta$, and this is the term $\log_2|a|$ above. In Koiran's application $\log_2|a|$ is bounded like the other coefficients, so nothing changes there. The paper \cite[\S17]{N} makes the same point and avoids the term by passing to an integral primitive element. For a monic $f$, the prime ideal estimate under a half-plane, and from it a prime of size polynomial in the degree and in the logarithm of the coefficients modulo which $f$ has a root, were obtained before by Baldwin and Sivek \cite[Corollary~3.3 and Theorem~2.1]{BS}, who reduce a polynomial that is not monic to a monic one \cite[\S5]{BS}. For a single polynomial, Proposition~\ref{prop:K9} with the bound for the discriminant in the proof of Theorem~\ref{thm:K8} gives their Theorem~2.1 again.
\end{remark}

\section{Proof of Theorem A, and the explicit threshold}\label{sec:proofA}
This section replaces Koiran's Theorems~8 and~1 and concludes.

\begin{thm}[Koiran's Theorem~8 from $\Ph\eta$]\label{thm:K8}
Assume $\Ph\eta$ with constant $C_0$, where $1/2\le\eta<1$. Let $S$ have a solution in $\C^n$, and let $M$ be as in Proposition~\ref{prop:koiran}. Then for every $x\ge4$,
\[
 \pi_S(x)\ \ge\ \frac{x}{2M\log x}-19\,C_0\,M^3x^{\eta}.
\]
\end{thm}

\begin{proof}
Let $R$, $N$ and $a$ be as in Proposition~\ref{prop:koiran}(2), let $a_R$ and $\Delta_R$ be the leading coefficient and the discriminant of $R$, and $K=\Q[X]/(R)$. The coefficients of $R$ are smaller than $2^M$ in absolute value. Hadamard's inequality for the Sylvester matrix of $R$ and $R'$ gives $|\Delta_R|\le((N+1)^{1/2}2^M)^{N-1}(N^{3/2}2^M)^{N}$, hence $\log_2|\Delta_R|\le2N\log_2(N+1)+2NM\le4M^2$. So $\log_2|a_R\Delta_R|\le5M^2$, and by Proposition~\ref{prop:K9}(2), $\log d_K\le M^3+4M^2\le5M^3$.

By Proposition~\ref{prop:koiran}(2), $\pi_S(x)\ge\pi_R(x)-\log_2a\ge\pi_R(x)-M$. By Proposition~\ref{prop:K9}(2) and~(3), and $\pi(x)\ge\Li(x)-C_0x^\eta$,
\begin{align*}
 \pi_R(x)&\ \ge\ \frac1N\Bigl(\Li(x)-C_0(5M^3+N+2)x^\eta-\frac N2\sqrt x-(2N+2)\cdot5M^2\Bigr)\\
 &\ \ge\ \frac{\Li(x)}{M}-8C_0M^3x^\eta-\frac{\sqrt x}2-20M^2 .
\end{align*}
Subtracting $M$ leaves $\Li(x)/M-8C_0M^3x^\eta-\frac12\sqrt x-21M^2$. For $x\ge4$ we have $\Li(x)\ge(x-2)/\log x\ge x/(2\log x)$ and $x^\eta\ge\sqrt x\ge2$, so $\frac12\sqrt x+21M^2\le11\,C_0M^3x^\eta$, and the claim follows.
\end{proof}

The shape of this bound is that of Koiran's Theorem~8 as corrected in his erratum \cite{K97e}: the error terms are not divided by the degree.

\begin{proof}[Proof of Theorem~\ref{thmA}]
Part (1) is Proposition~\ref{prop:koiran}(1). For (2), $A\le M$ gives $B=8A(\log_2A+3)\le32M^2\le16\,C_0M^3x^\eta$ for $x\ge4$. By Theorem~\ref{thm:K8} it suffices that $x/(2M\log x)\ge35\,C_0M^3x^\eta$, that is,
\[
 \frac{x^{1-\eta}}{\log x}\ \ge\ 70\,C_0M^4 .
\]
Put $\delta=(1-\eta)/2$. Since $\log x\le x^\delta/(e\delta)$ for all $x>0$, the left side is at least $e\delta\,x^{\delta}$, and the inequality holds as soon as $x\ge(140\,C_0M^4/(e(1-\eta)))^{2/(1-\eta)}$. As $140/e<52$, it holds for all $x\ge x_0$. The bit length of $x_0$ is at most $\frac2{1-\eta}\bigl(4\log_2M+\log_2\frac{52C_0}{1-\eta}\bigr)+2$, and $\log_2M=\log_2L+(n\log_2\sigma)^c$ is polynomial in the size of $S$.

It remains to pass from the gap to the class. Koiran's proof of \cite[Theorem~2, pp.~5--6]{K96b} uses the system only through the set $E=R_S\cap[1,x_0]$, of which it needs three properties: membership in $E$ has certificates of polynomial size, namely a solution modulo $p$ together with the primality of $p$; $|E|\le A$ if $S$ has no complex solution; and $|E|\ge B$ if it has one. Let $m$ be the integer with $A\le2^{m-2}<2A$, so that $m2^m\le B$. Arthur chooses $m$ random linear hash functions from the binary codes of the integers up to $x_0$ to $\{0,1\}^m$. Merlin must exhibit elements $y,y_1,\dots,y_m$ of $E$ such that $y$ collides with $y_i\ne y$ under the $i$-th function, for every $i$. If $|E|\ge m2^m$ such elements exist for every choice of the functions, and if $|E|\le2^{m-2}$ they exist with probability at most $1/2$, by Sipser's lemma as used in \cite[pp.~5--6]{K96b}. With $x_0$ as above all three properties hold under $\Ph\eta$. For a Turing-machine implementation, hard-code an integer $k\ge c$, a rational $\eta'$ with $\eta\le\eta'<1$, an integer $C'\ge C_0$, and integers $D\ge52C'/(1-\eta')$, $r\ge2/(1-\eta')$. Put $M_*=L\cdot2^{(n\lceil\log_2\sigma\rceil)^k}$ and $X=(DM_*^4)^r$. Then $M_*\ge M$, $\Ph{\eta'}$ holds with $C'$, and $X$ is a computable sufficient threshold of polynomial bit length. Thus the protocol decides $\HN$, with perfect completeness. This gives $\HN\in\AM$, and $\AM\subseteq\Pitwo$ \cite[abstract]{K96b}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corC}]
Hu's Corollary~9.6 gives $\Ph{8/9}$ with $C_0=\max\{1,2c(1/72)\}$ by Proposition~\ref{prop:PIT}(a), and then $52\,C_0M^4/(1-\eta)=468\,C_0M^4$ and $2/(1-\eta)=18$. The theorem of Cureton and Thorner is $\Zh{31/32}$, which gives $\Ph\eta$ for $\eta>31/32$ by Proposition~\ref{prop:PIT}(b). Apply Theorem~\ref{thmA}.
\end{proof}

\section{Consequences}\label{sec:cons}
This section proves Corollary~\ref{corD}. Throughout it we assume $\Ph\eta$ for some $\eta<1$, so that $\HN\in\AM$ by Theorem~\ref{thmA}, by a protocol with perfect completeness. Polynomial-time many-one reductions preserve membership in $\AM$ and in $\cl{coAM}$.

\subsection{Dimension}
Koiran proved that $\cl{DIM}$ is polynomial-time many-one reducible to $\HN$, with no hypothesis \cite[Theorem~5.8, p.~9]{K97}. His statement that $\cl{DIM}\in\AM$ under GRH \cite[Theorem~4.1, p.~6]{K97} is deduced from $\HN\in\AM$ \cite{K96b}, and GRH enters nowhere else. Hence $\cl{DIM}\in\AM$.

\subsection{The parametric Nullstellensatz}
The proof of \cite[Theorem~1]{A24} is a randomized polynomial-time reduction of $\cl{HNP}$ to $\HN$: the parameters are replaced by integers chosen at random below an explicit bound, and Koiran's algorithm is run on the specialized system \cite[\S3.4, pp.~8--9]{A24}. The reduction and its analysis are algebraic. Of Koiran's algorithm the proof uses that it decides $\HN$ in $\AM$ with perfect completeness, and it uses the bound of \cite[Theorem~7]{K96b} on the degree of a solution, which does not depend on GRH. The class $\AM$ is closed under such reductions, as recalled there. Hence $\cl{HNP}\in\AM$.

\subsection{Vanishing of Schubert coefficients}
For each classical type $Y\in\{A,B,C,D\}$, Pak and Robichaux reduce the vanishing problem to $\cl{HNP}$ \cite[Lemma~3.2 and proof of Theorem~3.4]{PR25} and its complement to $\cl{HNP}$ \cite[Lemma~1.9]{PR24b}, with type~$D$ supplied by the appendix joint with David E.~Speyer \cite[Appendix~C, Lemma~C.1]{PR24b}; in both papers GRH is used only in the quoted theorem $\cl{HNP}\in\AM$ \cite[Theorem~3.1]{PR25}, \cite[Theorem~1.8]{PR24b}. With the previous subsection, the vanishing problem is in $\AM\cap\cl{coAM}$ for all four types. If it were NP-hard under polynomial-time many-one reductions, then $\cl{NP}\subseteq\cl{coAM}$, that is $\cl{coNP}\subseteq\AM$, and the polynomial hierarchy would collapse to $\Sigtwo$ by the theorem of Boppana, H\aa stad and Zachos, quoted as \cite[Theorem~2.3]{BHZ} in \cite[p.~5]{PR25}. If it were coNP-hard, again $\cl{coNP}\subseteq\AM$. This is \cite[Corollary~1.4]{PR25} without GRH.

\subsection{Gromov--Witten invariants}
Pak, Robichaux and Xu reduce the question whether a three-pointed Gromov--Witten invariant of genus zero of a partial flag variety is nonzero to a version of $\cl{HNP}$ in which some exponents are integer unknowns, bounded and subject to linear inequalities \cite[Lemma~3.4]{PRX}. They place that version in $\AM$ by letting Merlin send the exponents and running the protocol for $\cl{HNP}$, with perfect completeness, on the resulting system \cite[Theorem~3.3 and its proof]{PRX}. GRH is used only in the quoted theorem $\cl{HNP}\in\AM$ \cite[Theorem~3.2]{PRX}. So the nonvanishing problem is in $\AM$, and if the vanishing problem, which is in $\cl{coAM}$, were NP-hard, the hierarchy would collapse to $\Sigtwo$ as in the previous subsection.

\subsection{Circuits and homogeneous systems}
Let the polynomials $f_i$ be given by arithmetic circuits with rational constants. Introduce a variable $y_g$ for each gate $g$, with the equation $y_g=x_i$ for an input gate labelled $x_i$, the equation $y_g=y_h+y_j$ or $y_g=y_hy_j$ for a sum or product gate with inputs $h,j$, the equation $by_g=a$ for a constant $a/b$, and $y_g=0$ for each output gate. The new system is sparse, of degree at most two and of polynomial size, and its solutions are the solutions of the original system together with the values of the gates. For a homogeneous system in $x_1,\dots,x_t$, adjoin variables $u_1,\dots,u_t$ and the equation $\sum_iu_ix_i=1$: the enlarged system has a solution exactly when the original one has a nonzero solution. Both are polynomial-time many-one reductions to $\HN$. So both problems are in $\AM$, which is \cite[Theorem~2.10]{M17} without GRH.

\subsection{Homogeneous systems of parameters}
Let $Z\subseteq\C^t$ be the set of common zeros of homogeneous polynomials $f_1,\dots,f_k\in\Q[z_1,\dots,z_t]$ of positive degree, given by arithmetic circuits with rational constants; let $N$ be the bit length of this description, with $t\le N$, and $d=\dim Z$.

\begin{proposition}\label{prop:hsop}
The integer $d$ and linear forms $L_1,\dots,L_d$ with integer coefficients of bit length polynomial in $N$, such that $Z\cap\{L_1=\dots=L_d=0\}=\{0\}$, can be computed in polynomial time with an oracle in $\Sigtwo$. Such forms are a homogeneous system of parameters of the homogeneous coordinate ring of $Z$.
\end{proposition}

\begin{proof}
For forms $\Lambda=(L_1,\dots,L_s)$ let $\mathrm{Good}(\Lambda)$ mean that the $f_i$ and the $L_r$ have no common zero other than $0$. This is the complement of the homogeneous problem of the previous subsection, so it is in $\cl{coAM}\subseteq\Sigtwo$. By the proof of \cite[Theorem~3.4, pp.~27--28]{M17} there is a polynomial $b$ such that, when $d\ge1$, some $\Lambda$ with $s=d$ and integer coefficients of bit length at most $b(N)$ is good: a resultant of degree at most $2^{N^3}$ in the coefficients does not vanish identically, hence not at every point of a grid of that size. For $s<d$ no $\Lambda$ is good, because each hyperplane lowers the dimension of a cone by at most one. So $d$ is the least $s\in\{0,\dots,t\}$ for which a good $\Lambda$ with coefficients of bit length at most $b(N)$ exists. For a binary string $w$, the statement that such a good $\Lambda$ exists whose encoding begins with $w$ is again in $\Sigtwo$, since the choice of $\Lambda$ merges with the leading existential quantifier. Asking it for $s=0,1,\dots$ finds $d$, and then extending $w$ one bit at a time finds $\Lambda$, in polynomially many queries. That a good $\Lambda$ with $s=d$ is a homogeneous system of parameters is the graded form of Noether's normalization lemma, as in \cite[Lemma~3.2 and proof of Theorem~3.4]{M17}.
\end{proof}

Mulmuley's theorem states this construction in the functional analogue of $\cl{PH}$ under GRH \cite[Theorem~3.4]{M17}; the proof above is his, with the search written out so that the level can be read off.

\section{Orbit closures and moment polytopes}\label{sec:orbits}
This section proves Theorem~\ref{thmE}. The idea is that the theorem of Hilbert and Mumford replaces closures by limits along one-parameter subgroups of a fixed torus; whether such a limit exists, and which it is, depends only on the signs of the exponents, and these are integers of polynomially many bits, which $0/1$-valued unknowns can carry.

For $b\in\Z^r$ and $t\in\C^\times$ write $\lambda_b(t)=(t^{b_1},\dots,t^{b_r})$, and $t^a=t_1^{a_1}\cdots t_r^{a_r}$ for $t\in(\C^\times)^r$, $a\in\Z^r$.

\begin{definition}\label{def:explicit}
An \emph{explicit representation} consists of a connected reductive group $G$, given as a closed subvariety of some $\C^l$ by polynomial equations with rational coefficients; of polynomials $\rho_{ij}$, $1\le i,j\le N$, with rational coefficients in the $l$ coordinates, such that $\rho=(\rho_{ij})$ is a rational representation of $G$ on $\C^N$, all polynomials being given by arithmetic circuits; and of vectors $a_1,\dots,a_N\in\Z^r$, in binary, such that for some homomorphism $\tau$ from $(\C^\times)^r$ onto a maximal torus of $G$ the matrix $\rho(\tau(t))$ is diagonal with entries $t^{a_1},\dots,t^{a_N}$. For the third problem in Theorem~\ref{thmE}(1), matrices $D_1,\dots,D_m\in\Q^{N\times N}$ that span the image of the Lie algebra of $G$ are given as well.
\end{definition}

Examples are products of groups $\GL_n$, $\mathrm{SL}_n$, $\mathrm{Sp}_n$, $\mathrm{SO}_n$ (for a split form) and tori, acting on tensors, symmetric and exterior powers, matrix tuples, representations of quivers, and direct sums of these, written out in coordinates; for $\GL_n$ the coordinates are those of $g$ and $\det(g)^{-1}$.

\begin{lemma}\label{lem:signs}
Let $a_1,\dots,a_N\in\Z^r$ have entries of absolute value at most $H\ge1$. For every $b\in\Z^r$ there is $b'\in\Z^r$ with entries of absolute value at most $N!\,H^N$ such that $a_j\cdot b'$ and $a_j\cdot b$ have the same sign ($+$, $0$ or $-$) for every $j$.
\end{lemma}
\begin{proof}
Let $\varepsilon_j\in\{1,0,-1\}$ be the sign of $a_j\cdot b$. The conditions $\varepsilon_ja_j\cdot x\ge1$ for $\varepsilon_j\ne0$ and $a_j\cdot x=0$ for $\varepsilon_j=0$ have the solution $x=b$. With $x=x^+-x^-$, $x^\pm\ge0$, and a slack variable for each inequality they become a system of $N$ equations $Cy=c$, $y\ge0$, with entries of $C$ of absolute value at most $H$ and entries of $c$ in $\{0,1\}$. As it is solvable, it has a solution whose nonzero coordinates belong to linearly independent columns of $C$. By Cramer's rule these coordinates are quotients of minors of absolute value at most $N!\,H^N$ with a common denominator $\Delta\ge1$, and $b'=\Delta(x^+-x^-)$ has the asserted properties.
\end{proof}

\begin{lemma}\label{lem:limit}
Let $a_1,\dots,a_N\in\Z^r$ be given in binary. The relation
\[
 \mathcal R(u,z):\qquad \text{there is } b\in\Z^r \text{ such that } \lim_{t\to0}\bigl(t^{a_1\cdot b}u_1,\dots,t^{a_N\cdot b}u_N\bigr)=z ,
\]
for $u,z\in\C^N$, holds if and only if a system of polynomial equations in $u$, $z$ and further unknowns, which is constructed in polynomial time, has a solution in the further unknowns.
\end{lemma}
\begin{proof}
The limit exists and equals $z$ if and only if, for every $j$: if $a_j\cdot b<0$, then $u_j=z_j=0$; if $a_j\cdot b=0$, then $u_j=z_j$; if $a_j\cdot b>0$, then $z_j=0$. So only the signs of the $a_j\cdot b$ matter, and by Lemma~\ref{lem:signs} one may assume $|b_i|\le N!\,H^N$. Write the $b_i$ with signs and $O(N\log(NH))$ binary digits as unknowns $\beta$ subject to $\beta^2=\beta$. A Boolean circuit of polynomial size computes from them bits $s_j^-,s_j^0$ that say whether $a_j\cdot b<0$ and whether $a_j\cdot b=0$; with an unknown for each gate, conjunction and negation are the equations $\gamma=\alpha\beta$ and $\gamma=1-\alpha$. Add the equations $s_j^-u_j=0$, $(1-s_j^0)z_j=0$, $s_j^0(u_j-z_j)=0$.
\end{proof}

\begin{proposition}[Hilbert, Mumford, Kempf]\label{prop:HM}
Let $G$ have an explicit representation on $V=\C^N$, let $v\in V$, and let $Z\subseteq V$ be a closed $G$-stable set. Then $\overline{Gv}\cap Z\ne\varnothing$ if and only if there are $g\in G$ and $z\in Z$ with $\mathcal R(gv,z)$.
\end{proposition}
\begin{proof}
If $\mathcal R(gv,z)$, then $z$ is a limit of points $\tau(\lambda_b(t))gv$ of $Gv$. Conversely, if $\overline{Gv}$ meets $Z$, there is a one-parameter subgroup $\delta\colon\C^\times\to G$ such that $\lim_{t\to0}\delta(t)v$ exists and lies in $Z$ \cite[Theorem~1.4]{Kempf}. Since $G$ is connected, $\delta=g^{-1}\delta'g$ for some $g\in G$ and a one-parameter subgroup $\delta'$ of the torus $\tau((\C^\times)^r)$; as $\tau$ is surjective, a power $\delta'^k$, $k\ge1$, is $\tau\circ\lambda_b$ for some $b$. Then $\lim\tau(\lambda_b(t))gv=g\lim\delta(t)^kv=g\lim\delta(t)v\in Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmE}(1)]
In each case the conditions found below are turned into equations by the circuits for $G$ and $\rho$, with an unknown for each gate, and by Lemma~\ref{lem:limit}.

\emph{Null cone.} By Proposition~\ref{prop:HM} with $Z=\{0\}$, $v$ is in the null cone if and only if there is $g\in G$ with $\mathcal R(\rho(g)v,0)$.

\emph{Intersection.} We claim that $\overline{Gv}\cap\overline{Gw}\ne\varnothing$ if and only if there are $g,g',k\in G$ and $z\in\C^N$ with
\[
 \mathcal R(\rho(g)v,z),\qquad \mathcal R(\rho(g')w,\rho(k)z).
\]
If these hold, $z\in\overline{Gv}$ and $\rho(k)z\in\overline{Gw}$, so $z$ is in both closures. Conversely, if the closures intersect, their intersection is closed and $G$-stable and contains a closed orbit $Z$, an orbit of least dimension. Proposition~\ref{prop:HM} gives $g,g'$ and $z,z'\in Z$ with $\mathcal R(gv,z)$ and $\mathcal R(g'w,z')$, and $z'=kz$ for some $k$. That the closures intersect if and only if all invariants agree at $v$ and $w$ is the fundamental fact of geometric invariant theory that disjoint closed $G$-stable sets are separated by an invariant.

\emph{Closed orbits.} Let $q=\dim Gv$, the rank of the matrix with columns $D_1v,\dots,D_mv$; if $q=0$, the orbit of the connected group $G$ is a point. Let $q\ge1$. Then $Gv$ is not closed if and only if there are $g\in G$ and $z$ with $\mathcal R(\rho(g)v,z)$ and $\dim Gz<q$. Indeed, such a $z$ lies in $\overline{Gv}$ and not in $Gv$; and if $Gv$ is not closed, $\overline{Gv}$ contains a closed orbit $Z\ne Gv$, of smaller dimension, and Proposition~\ref{prop:HM} applies. The condition $\dim Gz<q$ says that the matrix with columns $D_1z,\dots,D_mz$ is a product of an $N\times(q-1)$ and a $(q-1)\times m$ matrix, whose entries are further unknowns.
\end{proof}

For Theorem~\ref{thmE}(2) let $G=\GL_{n_1}(\C)\times\dots\times\GL_{n_m}(\C)$, let $T$ be the diagonal torus, $r=n_1+\dots+n_m$, and $U$ the group of $m$-tuples of upper unitriangular matrices. A point $p$ of the positive Weyl chamber is an $m$-tuple of vectors $p^{(i)}\in\Q^{n_i}$ with nonincreasing entries. Let $p^*$ be the tuple of the vectors $(-p^{(i)}_{n_i},\dots,-p^{(i)}_1)$.

\begin{proposition}[after Franz]\label{prop:franz}
Let $v\ne0$. Then $p\notin\Delta(v)$ if and only if for generic $h\in G$ there are $u\in U$ and $b\in\Z^r$ with $(a_j+p^*)\cdot b>0$ for every $j$ such that $(uhv)_j\ne0$.
\end{proposition}
\begin{proof}
Let $\ell\ge1$ be such that $\ell p$ is integral, let $\lambda^*=\ell p^*$, and let $x$ be a highest weight vector of the irreducible representation $V_{\lambda^*}$ with highest weight $\lambda^*$, the dual of the one with highest weight $\ell p$. By the shifting trick of Ness, Mumford and Brion, $p\notin\Delta(v)$ if and only if for generic $h\in G$ the vector $(hv)^{\otimes\ell}\otimes x$ is in the null cone of $\operatorname{Sym}^\ell(V)\otimes V_{\lambda^*}$ \cite[(3.30), p.~43]{BFGOWW}. For a one-parameter subgroup $\delta$ of $G$ and a nonzero vector $y$ of a rational representation let $\operatorname{ord}_\delta(y)$ be the least exponent of $t$ in $\delta(t)y$. Leading terms multiply, so by the theorem of Hilbert and Mumford the condition on $h$ says that there is a $\delta$ with
\begin{equation}\label{eq:ord}
 \ell\operatorname{ord}_\delta(hv)+\operatorname{ord}_\delta(x)>0 .
\end{equation}
If $u\in U$ and $\delta=u^{-1}\lambda_bu$, then $\operatorname{ord}_\delta(hv)=\operatorname{ord}_{\lambda_b}(uhv)$ is the least of the $a_j\cdot b$ with $(uhv)_j\ne0$, and $\operatorname{ord}_\delta(x)=\operatorname{ord}_{\lambda_b}(ux)=\ell p^*\cdot b$, because $U$ fixes $x$. So for these $\delta$ the condition \eqref{eq:ord} is the one of the proposition. It remains to see that $\delta$ can be taken of this form. The group $P(\delta)$ of the $g\in G$ for which $\lim_{t\to0}\delta(t)g\delta(t)^{-1}$ exists is parabolic, and for $g\in P(\delta)$ one has $\operatorname{ord}_{g\delta g^{-1}}=\operatorname{ord}_\delta$, since $\delta(t)g^{-1}y=(\delta(t)g^{-1}\delta(t)^{-1})\delta(t)y$ and the first factor has an invertible limit. The intersection of $P(\delta)$ with the group of upper triangular tuples contains a maximal torus $T'$ of $G$. All maximal tori of $P(\delta)$ are conjugate in $P(\delta)$, so after conjugation by an element of $P(\delta)$ the subgroup $\delta$ lies in $T'$, and $T'=u^{-1}Tu$ for some $u\in U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmE}(2)]
Let $D\ge1$ be a common denominator of the entries of $p$. Replace $h$ by a tuple of matrices with independent indeterminate entries $y$, and adjoin the inverses of their determinants as unknowns. The unknowns are these inverses, the entries of $u\in U$, the binary digits of $b$, bounded by Lemma~\ref{lem:signs} for the vectors $D(a_j+p^*)\in\Z^r$, and a value for each gate of the circuits for $\rho$ and for the bits $s_j$ that say whether $D(a_j+p^*)\cdot b\le0$. The equations are those of the gates and $s_j(uhv)_j=0$ for $1\le j\le N$. By Proposition~\ref{prop:franz} this system with parameters $y$ has a solution over an algebraic closure of $\Q(y)$ if and only if $p\notin\Delta(v)$.
\end{proof}

\begin{proof}[Proof of the last part of Theorem~\ref{thmE}]
Given $\Ph\eta$, the problems $\HN$ and $\HNP$ are in $\AM$ by Theorem~\ref{thmA} and Corollary~\ref{corD}(2). (Both are in $\cl{CH}$ with no hypothesis \cite[Theorem~1.1]{AGS}.) If the intersection problem were coNP-hard, or membership in $\Delta(v)$ NP-hard, then $\cl{coNP}\subseteq\AM$, and the hierarchy would collapse as in Section~\ref{sec:cons}.
\end{proof}

\begin{remark}
(i) If $Gw$ is closed, Proposition~\ref{prop:HM} with $Z=Gw$ shows that $w\in\overline{Gv}$ if and only if $\mathcal R(\rho(g)v,\rho(k)w)$ for some $g,k\in G$; so this problem, too, reduces to $\HN$. (ii) The equations of Lemma~\ref{lem:limit} use only the values $0$ and $1$, and Kempf's theorem holds over every algebraically closed field. So the reductions for the null cone and for the intersection problem work over an algebraic closure of a finite field, and the two problems are in $\cl{CH}$ there as well \cite[Theorem~1.1]{AGS}. (iii) Geometrically, Proposition~\ref{prop:franz} says that $p\in\Delta(v)$ if and only if, for generic $h$, the point $-p^*$ lies in the convex hull of the weights of $uhv$ for every $u\in U$.
\end{remark}

\section{What remains open}
The half-plane theorems are the whole of the hypothesis, and they are unrefereed. Public Lean formalizations are reported for the theorem of Cureton and Thorner and for Hu's Theorem~1.2. Checking either formalized input would discharge the corresponding hypothesis of Corollary~\ref{corC}; neither certificate was checked here. For the intersection of orbit closures the half of the question of Lysikov and Walter that concerns $\cl{coAM}$ remains. Koiran's question whether $\HN\in\cl{NP}$ is untouched: his Theorem~10 shows that the count of primes cannot give it \cite[\S6]{K96}. The method gives nothing in positive characteristic, where $\cl{CH}$ is the best bound known \cite{AGS}. Other results that assume GRH in order to reduce complex data modulo small primes may yield in the same way; none beyond Corollary~\ref{corD} has been examined here.

\section*{Note on method}
The statement that a fixed zero-free half-plane suffices for Koiran's theorem, with its proof, was produced by GPT-6 Astra (ChatGPT Pro mode) and edited by GPT-6.2 Astra at reasoning effort ultra (Codex); it is Proposition~17.2 of \cite{N}. The same model, GPT-6 Astra (ChatGPT Pro mode), produced items (4) and~(5) of Corollary~\ref{corD} under a hypothesis of GRH type. The derivation from Hu's corollary and the first three items of Corollary~\ref{corD} were produced by Claude Opus 5.5 at effort max. That derivation and items (1) to~(5) were checked by Claude Opus 5.5 at effort high, which read Koiran's article, the half-plane preprints at their main statements and the reductions of \cite{A24} and \cite{PR25} at the places where GRH enters. This text was written by Claude Fable 5.2 at effort max, which derived Sections~\ref{sec:count} and~\ref{sec:proofA} again, added the term for the leading coefficient and the explicit threshold, and read every source at the cited places, with these exceptions: \cite{LO}, \cite{BHZ} and \cite{Lac} were not opened and are cited as \cite{FSW}, \cite{PR25} and \cite{BS} describe them. Claude Opus 5.5 at effort high then checked the text, recomputing every constant of Sections~\ref{sec:count} and~\ref{sec:proofA} and reading the sources at the cited places, with the same exceptions; it also found the papers \cite{FSW} and \cite{BS}, which Claude Fable 5.2 at effort max then read at the cited statements. No human has checked this note, and nothing in it is formalized. Our text is dedicated to the public domain under CC0~1.0. The records of the checks are kept at \url{\recordurl}. Version~2 (1 December 2026): a run of GPT-6 Astra (OpenAI), ChatGPT Pro mode, that audited the paper corrected the input conventions and the rounding, the historical estimate for polynomials that are not monic, the normalization of the analytic constant, the equations of the input gates, credits and source locators, and the statements on formalization and scope. Claude Opus 5.5 at effort max then read every change and the whole of this version step by step, opened Koiran's report at Sections~4 and~5 and his erratum, and the Hexagon record of \cite{Hu}, found the paper \cite{RZ}, which neither version~1 nor the audit had cited, read it, and added the paragraph on it, Corollary~\ref{corD}(6) and the sentence on \cite{Alp,GRHLean,AxERH,RHCM}. The reductions of Theorem~\ref{thmE}(1) for the null cone and for the intersection problem were found by GPT-6 Astra (ChatGPT Pro mode) in a research run of 21 November 2026 that is not published; Claude Opus 5.5 at effort max read their proofs on 1 December 2026, added the problem of closed orbits and Theorem~\ref{thmE}(2), and wrote Section~\ref{sec:orbits}. The equivalences of that section were compared with known answers by a program: 24 pairs of binary quartics under $\mathrm{SL}_2$ (closures intersect if and only if the two basic invariants agree), 30 quartics (closed orbits), and four classes of three-qubit states (64 spectra each, against the known polytopes), without a disagreement. Theorem~\ref{thmE} has been read by its author model only.

\end{document}